\documentclass{amsart}
\usepackage[english]{babel}
\usepackage{amssymb,amsfonts,amsthm,amsmath,fullpage,enumitem,url,hyperref}

\newcommand{\R}{\mathbf{R}}
\newcommand{\N}{\mathbf{N}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\inpd}[1]{\langle#1\rangle}
\newcommand{\df}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\e}{e}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator*{\Res}{Res}

\title{Computation of sieve integrals using the Brion formula}

\author{}
\email{sary.drappeau@uca.fr}
\address[Sary Drappeau]{Université Clermont Auvergne, Institut Universitaire de France, Laboratoire de Mathématiques Blaise Pascal, 3 place Vasarely, Aubière 63178, France}

\date{\today}

\begin{document}

\begin{abstract}
  We report on an algorithm, produced by an LLM, which computes arbitrarily precise rigorous bounds on integrals of the shape~$I(P) = \int_P \frac{\df t}{t_1 \dotsb t_d}$ where~$P\subset \R_{>0}^d$ is a convex compact polytope.
  This type of integrals appears frequently in sieve theory, along with their variants~$I^*(P) = \int_P B(t_d / t_{d-1}) \frac{\df t}{t_1 \dotsb t_d}$, where~$B(u) = u\omega(u)$ and $\omega$ is the Buchstab function.

  The idea behind the algorithm is to use a formula of Brion (1988) in a way that expresses~$I(P)$ as another integral, of an explicit analytic function (given in terms of a vertex cones decomposition of~$P$) over the ($d-1$)-dimensional simplex~$\Delta=\{x\in \R_{>0}^d, \sum_i x_i = 1\}$, which is then integrated by a simplex cubature rule. The two steps in this strategy bear resemblance with a recent algorithm of Drappeau-Mounier (reduction to powers of linear forms; explicit integration of these on the polytope), but differ in how they are realized in practice.

  The algorithm has been implemented in Sage (Python/Cython).
\end{abstract}

\maketitle

\section{Introduction}

This note continues the investigation, started in~\cite{DrappeauMounier2026}, on ways to obtain fast, precise and rigorous bounds on integrals of the shape
\begin{equation}
  \label{eq:def-IP}
  I(P) = \int_P \frac{\df t}{t_1 \dotsb t_d},
\end{equation}
where~$P\subset \R_{>0}^d$ is a convex compact polytope. We refer to \cite{DrappeauMounier2026} for history and references on this type of integrals, and its relevance to problems in sieve theory.

The obvious difficulty in estimating~\eqref{eq:def-IP} is that the integrand~$1/t_1 \dotsb t_d$ is not in a form that allows an explicit integration, contrarily to polynomials, say (\cite{Lasserre1983,Brion1988,BaldoniEtAl2011}).
In~\cite{DrappeauMounier2026}, this issue is resolved by taking polynomial approximations (Taylor expansions). In the course of that work, we also considered the idea of passing through exponentials of linear forms, whose integrals over polytopes are also explicitly computed in~\cite{Brion1988}. For reasons we explain below, we ended up convinced that this lead was hopeless and abandoned it.

Subsequently, we fed this idea to an LLM, which did manage to turn it into a practical and efficient algorithm, and this note intends to describe this algorithm and the underlying ideas.

\subsection{Context}

The starting point is the following formula, due to Brion~\cite{Brion1988} (see also~\cite[Section~12.2]{BeckRobins2007}): let $V$ be the set of vertices of~$P$; for each~$v\in V$, let~$C_v$ be a triangulation of the cone of~$P$ at vertex~$v$ into simplicial cones; and for each~$c\in C_v$, let~$G_c$ be the set of~$d$ outwards rays from~$v$ which generate the cone~$c$, and~$\det(G_c)$ their determinants. For all~$x\in \R^d$, let
\begin{equation}
  E_P(x) := \int_P \e^{-\inpd{x, t}} \df t  \label{eq:def-EP}.
\end{equation}
Then by~\cite[Théorème~p.~661]{Brion1988}
\begin{equation}
  E_P(x) = \sum_{v\in V} \sum_{c\in C_v} \frac{\abs{\det G_c} \e^{-\inpd{x, v}}}{\prod_{g\in G_c} \inpd{x, g}}. \label{eq:brion}
\end{equation}
This can be seen as a special case of a more general relation, which holds for a function of a linear form~$f(\inpd{x, t})$, see Section~6.1 and Proposition~6.1.4 of~\cite{BurgosGilEtAl2014}.

The relation with~$I(P)$ is that
\begin{equation}
  \label{eq:IP-intEP}
  I(P) = \int_P \prod_{i=1}^d \frac{\df t_i}{t_i} = \int_P \prod_{i=1}^d \int_0^\infty \e^{-x_i t_i} \df x_i \df t_i = \int_{\R_{>0}^d} E_P(x) \df x,
\end{equation}
and thus the formula~\eqref{eq:brion} yields
\begin{equation}
  \label{eq:IP-explicit-rough}
  I(P) = \int_{x\in \R_{>0}^d} \sum_{v\in V} \sum_{c\in C_v} \frac{\abs{\det G_c} \e^{-\inpd{x, v}}}{\prod_{g\in G_c} \inpd{x, g}} \df x.
\end{equation}
In the context of the work~\cite{DrappeauMounier2026}, this lead was considered, as an alternative way\footnote{In~\cite{DrappeauMounier2026} instead we relied on a similar formula for polynomials (see~\cite[Corollaire~1, p.~661]{Brion1988}), for which we had to carry out a polynomial approximation.} to resolve the integral over~$P$, in exchange for a new integral over the fixed domain~$\R_{>0}^d$. However the issue of numerically computing the~$x$-integral, along with the singular behaviour of each individual term in the integrand along the hyperplanes~$g^\perp$, led us to believe this route would be unfruitful.

Subsequently, this starting point was submitted to an LLM, and it did succeed in turning it into a practical and fast algorithm.
This note's purpose is to describe the mathematical ideas underlying it.

\subsection{Result}

Recall the definition of~$E_P(x)$ in~\eqref{eq:def-EP}, and for all~$x\in \R_{>0}^d$, define
\begin{equation}
  \label{eq:def-FP}
  F_P(x) := \int_0^\infty E_P(rx) r^{d-1} \df r.
\end{equation}
Let also
\[ \Delta = \{x\in\R_{>0}^d, \sum_i x_i = 1\} \]
be the open simplex. Since~$P\subset \R_{>0}^d$, we have that~$P$ is contained in a certain bounding box~$\prod_i [c_i - r_i, c_i + r_i]$ with~$0\leq r_i<c_i$. Let
\begin{equation}
  \label{eq:def-eta}
  \eta = \max_i r_i/c_i.
\end{equation}
By changing variables, we get
\begin{equation}\label{eq:IP-reduction}
  I(P) = I(P'),
\end{equation}
where
\[ P' = \{u \in \R_{>0}^d, (c_i u_i)_i \in P\} \subset [1-\eta, 1 + \eta]^d. \]
In what follows, we keep the notation~$P$ and assume that
\begin{equation}
  \label{eq:P-bound-hyp}
  P \subset [1-\eta, 1+\eta]^d.
\end{equation}
The fast numerical computation of~$I(P)$ described here relies on the successful combination of the following four simple facts.

\begin{theorem}\label{th:main}
  \begin{enumerate}[label=(\roman*)]
    \item We have
    \begin{equation}
      \label{eq:rel-IP-intFP}
      I(P) = \int_\Delta F_P(x) \df x.
    \end{equation}
    \item For all~$x\in \R_{>0}^d$, we have
    \begin{equation}
      \label{eq:brion-log}
      F_P(x) = - \sum_{v\in V} \sum_{c\in C_v} \frac{\abs{\det G_c} \log\inpd{x, v}}{\prod_{g\in G_c} \inpd{x, g}}.
    \end{equation}
    \item We also have, for all~$x\in \R_{>0}^d$, the expression
    \begin{equation}
      \label{eq:feynman}
      F_P(x) = (d-1)! \int_P \frac{\df t}{\inpd{x, t}^d}.
    \end{equation}
    In particular, the map~$F_P$ is analytic in~$\R_{>0}^d$.
    \item Let~$S$ be a cubature rule on~$\Delta$ with non-negative weights,
    \[ S(f) = \sum_{j\in J} w_j f(x_j), \qquad (x_j\in \Delta, w_j\geq 0), \]
    which is exact in degree at most~$N\in\N$, meaning~$S(f) = \int_\Delta f$ for all~$f\in \R[X]$ with~$\deg(f) \leq N$. Assume that the polytope~$P$ satisfies~\eqref{eq:P-bound-hyp}.
    Then
    \begin{equation}
      \label{eq:IP-bound}
      \abs{I(P) - S(F_P)} \leq 2 \vol(P) E_d(N),
    \end{equation}
    where
    \begin{equation}
      \label{eq:simplebound-E}
      E_d(N) := \frac2{(1 - \eta)^d} \binom{N+d}{d-1} \Big(\frac{\eta}{1 + \sqrt{1 - \eta^2}}\Big)^{N+1}.
    \end{equation}
  \end{enumerate}
\end{theorem}

The equality between~\eqref{eq:feynman} and \eqref{eq:brion-log} is the special case~$f(z) = -\log z$ of~\cite[Proposition~6.1.4]{BurgosGilEtAl2014}.

A known example of a cubature rule~$S$ on the simplex~$\Delta$ satisfying the requirements in~(iv) is the Stroud conical product of Gauss-Jacobi quadrature rules~\cite[Section~2.4]{Stroud1971}. It is exact in degree~$N$ as soon as we pick at least~$m(N) := \ceil{(N+1)/2}$ nodes in each coordinate. The number of terms of the~$j$-sum then becomes~$m(N)^{d-1} \asymp N^{d-1}$. The quantity~$E_d(N)$ represents an upper-bound for the approximation of~$F_P$ by polynomials of degree at most~$N$:
\[ \inf_{\substack{f\in \R[X_1, \dotsc, X_d] \\ \deg(f) \leq N}} \|F_P - f\|_{\infty, P} \leq (d-1)! \vol(P) E_d(N), \]
and the explicit bound given in~\eqref{eq:simplebound-E} will eventually be obtained from~\eqref{eq:feynman}.

The four steps given in Theorem~\ref{th:main} combine to give an algorithm in polynomial time~$O(p^{d-1})$ in the precision~$p$ measured in bits (so that the precision of the final value is of the order of~$2^{-p}$), as in~\cite{DrappeauMounier2026}.
This analysis depends on the value of~$\eta$, given in terms of~$P$ by~\eqref{eq:def-eta}. In practice, the computation requires splitting the polytope into well-balanced parts, for instance by hyperplanes parallel to the axes, as described in~\cite[Section~2.1.1]{DrappeauMounier2026}.

\subsection{Comparison with Taylor approximation and polynomial integration~\cite{DrappeauMounier2026}}

There are similarities between the strategy above, and the one described in~\cite{DrappeauMounier2026}.

In~\cite{DrappeauMounier2026}, the ``polytope'' aspect of the problem is resolved by taking polynomial approximations to~$1/t_1 \dotsb t_d$; in exchange, what we lose is the presence of a large number of new polynomials whose integrals need to be evaluated. The main issue, from the computational point of view, is the ``Waring rank'' problem~\cite[eq.~(13)]{BaldoniEtAl2011}: we eventually need to evaluate~$O(N^{d-1})$ many terms given by an explicit expression similar to~\eqref{eq:brion}; the number~$N^{d-1}$ corresponds to the order of magnitude of the Waring rank of generic homogeneous degree~$N$ polynomials in~$d$ variables~\cite{BrambillaOttaviani2008}.

Here, the ``polytope'' aspect of the problem is resolved by introducing the auxiliary integral over the simplex~$\Delta$~\eqref{eq:rel-IP-intFP}. The downside is the presence of this new integral: it is eventually evaluated by a cubature using~$O(N^{d-1})$ many nodes, with an error term described by a polynomial approximation to~$1/t_1 \dotsb t_d$. One notable difference with~\cite{DrappeauMounier2026} is that the polynomial approximation itself is never actually used, save for the sole purpose of bounding the error term~\eqref{eq:IP-bound}.

Note the similarity of the bound~$O(N^{d-1})$ between the Waring rank and the number of nodes of the cubature rule. There is a close connection between the Waring rank problem and cubature rules on various domains; see~\cite{Reznick1992},~\cite{LyubichVaserstein1993} or~\cite[Theorem~2.1]{NozakiSawa2014} (relating Waring ranks with cubature rules on spheres).

\section{Proof of Theorem~\ref{th:main}}

The arguments behind Theorem~\ref{th:main} are very simple; our main task is to motivate them. We start with the expression~\eqref{eq:IP-explicit-rough} and note its two main analytic issues:
\begin{itemize}
  \item the linear forms in the denominators~$\inpd{x, g}$ vanish along hyperplanes~$g^\perp$.
  \item the linear forms~$\inpd{x, g}$ tend to~$0$ as~$x\to 0$ in~$\R^d$.
\end{itemize}
The singularities must compensate between terms, since obviously~$E_P(x)$ is analytic in~$x$ from~\eqref{eq:def-EP}, however we did not see an immediate way to resolve them in a simple way at the level of each term. We expected any method using the explicit formula from~\eqref{eq:brion} to encounter severe difficulties, compared with the arguments of~\cite{DrappeauMounier2026}. This is the main reason why this line of research was not carried further.

\subsection{Integration along the radius}

The LLM agent working on this focused on the second analytic issue, and tried to solve it by integrating along the radius first. Retrospectively, this is a natural way forward, given the linearity of~$\inpd{x, g}$.

\begin{proof}[Proof of~\eqref{eq:rel-IP-intFP}]
  We change variables, writing every~$x\in \R_{>0}^d$ as~$x = ry$ with~$r>0$ and~$y\in\Delta$. We get~$\df x = r^{d-1} \df y \df r$ with~$\df y = \df y_1 \dotsb \df y_{d-1}$, and thus
  \[ I(P) = \int_\Delta \int_0^\infty E_P(ry) r^{d-1} \df r \df y = \int_\Delta F_P(x) \df x \]
  after renaming~$y$ to~$x$.
\end{proof}

From there, three things are left to obtain:
\begin{itemize}
  \item a convenient formula to compute~$F_P(x)$ explicitly,
  \item a way to compute the~$\Delta$-integral, by means of cubature for instance,
  \item some information on the regularity of~$F_P(x)$, which will serve to bound the error term in the cubature.
\end{itemize}
Modulo these points, the situation is nicer now than it was in \eqref{eq:IP-intEP}, since integration is now being performed on the bounded domain~$\Delta$.

\subsection{Brion-like expression for~$F_P$}

First we look for an explicit, ``Brion-like'' formula for~$F_P(x)$, analogous to~\eqref{eq:brion}.

\begin{proof}[Proof of~\eqref{eq:brion-log}]
  For all~$x\in\R_{>0}^d$ and~$v\in V$, denote
  \[ p_v(x) := \sum_{c\in C_v} \frac{\abs{\det G_c}}{\prod_{g\in G_c} \inpd{x, g}} \qquad (x\notin Z_P := \bigcup_{c\in C_v} \bigcup_{g\in G_c} g^\perp). \]
  Note that~$p_v$ is homogeneous of degree~$-d$. Let~$x\in \Delta\setminus Z_P$. Using~\eqref{eq:def-FP} and \eqref{eq:brion}, we get
  \begin{align*}
    F_P(x) ={}& \int_0^\infty \sum_{v\in V} p_v(rx) \e^{-r\inpd{x, v}} r^{d-1} \df r \\
    ={}& \int_0^\infty \sum_{v\in V} p_v(x) \e^{-r\inpd{x, v}} \frac{\df r}r.
  \end{align*}
  Here we wish to push the~$r$-integral inwards, however the singular behaviour at~$0$ needs to be handled first. From~\eqref{eq:def-EP}, $E_P$ is obviously analytic on~$\R^d$, so that the integrand here is regular at~$0$, thus
  \begin{equation}
    \label{eq:FP-limit}
    F_P(x) = \lim_{\eps \to 0^+} F_P(x, \eps), \qquad F_P(x, \eps) = \int_\eps^\infty \sum_{v\in V} p_v(x) \e^{-r\inpd{x, v}} \frac{\df r}r.
  \end{equation}
  On the other hand, exchanging sum and integrals, we get for all~$\eps>0$
  \begin{align*}
    F_P(x, \eps) {}&= \sum_{v\in V} p_v(x)\int_\eps^\infty \frac{\e^{-r\inpd{x, v}} \df r}r \\
    &= \sum_{v\in V} p_v(x) (-\log\inpd{x, v} - \log(\eps) - \gamma + O(\eps))
  \end{align*}
  where~$\gamma$ is the Euler-Mascheroni constant. By boundedness of~$F_P(x, \eps)$ as~$\eps \to 0$, we have~$\sum_{v\in V}p_v(x) = 0$, which makes the contributions of both~$\log\eps$ and~$\gamma$ vanish, and we are left with
  \[ F_P(x, \eps) = - \sum_{v\in V} p_v(x) \log\inpd{x, v} + O(\eps), \]
  which along with~\eqref{eq:FP-limit} implies~\eqref{eq:brion-log}.
\end{proof}

\subsection{Analytic expression for~$F_P$}

Note that each term in the right-hand side of~\eqref{eq:brion-log} remains singular on hyperplanes~$g^\perp$; it has however the strong benefit that integration is now being performed on the bounded domain~$\Delta$, on which we know that~$F_P$ itself is analytic, from the right-hand side of~\eqref{eq:def-FP} and~\eqref{eq:def-EP} (thus the singularities must compensate among terms in~\eqref{eq:brion-log}).

With the view of evaluating the integral in~\eqref{eq:rel-IP-intFP} numerically by a cubature rule, the bound on the error will depend on the regularity of~$F_P$, which prompts us to look for an analogue, for~$F_P$, of the expression~\eqref{eq:def-EP}.

\begin{proof}[Proof of~\eqref{eq:feynman}]
  In the definition~\eqref{eq:def-FP}, we insert~\eqref{eq:def-EP} and exchange the order of integration: we obtain for all~$x\in \Delta$ the expression
  \[ F_P(x) = \int_P \int_0^\infty \e^{-r \inpd{x, t}} r^{d-1} \df r \df t = \Gamma(d) \int_P \inpd{x, t}^{-d} \df t \]
  with~$\Gamma$ the Euler Gamma function, and thus~\eqref{eq:feynman} follows.
\end{proof}

Comparing~$I(P)$ with the integral (over~$P$) of~\eqref{eq:feynman}, we extract the identity
\[ \frac1{t_1 \dotsb t_d} = (d-1)! \int_\Delta \frac{\df x}{\inpd{x, t}^d}, \]
well known in theoretical physics as the Feynman parametrization~\cite[p.~785]{Feynman1949} (see~\cite[eq.~(2.171)]{Weinzierl2022} with~$\nu_i = 1$). It is also a particular case of the Hermite-Genocchi formula for divided differences of~$f(z) = 1/z$~\cite[p.~77]{Hermite1877} (see also~\cite[p.64]{Boor2005}).

\subsection{Executing the integration over~$\Delta$ using a cubature rule}

Now we are ready to execute the final step. A natural cubature rule to use for integration over the simplex~$\Delta$ is the Stroud conical product of Gauss-Jacobi rules, described in~\cite[Section~2.4]{Stroud1971}.
The weights are then non-negative~\cite[eq.~(2.7.3.8)]{DavisRabinowitz2007}, which is a desirable feature when looking for good error estimates (see the discussion in~\cite[Section~1.5]{Stroud1971}).

The error bound may be given in terms of high derivatives (as in \emph{e.g.}~\cite[pp.~35--36]{DavisRabinowitz2007}), however it is convenient here to express it in terms of polynomial approximation bounds on~$F_P$.

\begin{proof}[Proof of~\eqref{eq:IP-bound}]
  Suppose that~$w_j\geq 0$, $x_j \in \Delta$ ($j\in J$ with~$J$ finite) are given such that the functional
  \[ S(f) := \sum_{j\in J} w_j f(x_j) \]
  satisfies~$S(f) = \int_\Delta f$ for any polynomial~$f$ of total degree at most~$N$. Let~$f$ be any such polynomial, and let~$\eps_N := \|F_P - f\|_{\infty, P}$. Then we have the following classical bound, sometimes referred to as Lebesgue's inequality (see~\cite[Theorem~3.1.1]{BrassPetras2011}):
  \[ I(P) - S(F_P) = \int_\Delta F_P - S(F_P) = \int_\Delta(F_P - f) - S(F_P - f), \]
  so that by the triangle inequality and using~$\abs{S(F_P - f)} \leq \sum_j w_j \eps_N = \eps_N S(1)$,
  \[ \abs{I(P) - S(F_P)} \leq \eps_N \times(\int_\Delta1 + S(1)) = 2\eps_N \vol(\Delta) \]
  since~$S(1) = \int_\Delta 1 = \vol(\Delta)$.

  It remains to bound~$\eps_N$ for a good choice of polynomial~$f$. To do this we start from the expression~\eqref{eq:feynman}, and we look for a good polynomial approximation for~$x\mapsto 1/\inpd{x, t}^d$.
  Recall that by our reduction made in~\eqref{eq:IP-reduction}, we have~$\abs{t_i-1} \leq \eta$ for all~$t\in P$. Thus, letting~$t_i = 1 - u_i$ and since~$\sum_i x_i = 1$, we have
  \[ F_P(x) = (d-1)! \int_{1-P} \frac{\df u}{(1 - \inpd{x, u})^d} \]
  with~$1-P = \{u\in \R^d, 1-u \in P\}$.
  Let~$u\in 1-P$ and~$\lambda = \eta^{-1}\inpd{x, u}$; note that~$\abs{\lambda}\leq 1$.
  Expanding the integrand in terms of a Chebyshev series,
  \[ \frac1{(1-\eta \lambda)^d} = \sum_{n\geq 0} c_{n, d} T_n(\lambda); \]
  we will be free to pick~$f(x) = (d-1)! \int_{1-P} \sum_{0\leq n \leq N} c_{n, d} T_n(\inpd{x, u}/\eta) \df u$, which gives
  \[ \eps_N \leq (d-1)! \vol(P) \sum_{n>N} \abs{c_{n, d}}, \]
  and our task is to upper-bound~$c_{n, d}$. For~$n\geq 1$, letting~$\varrho = \eta / (1+\sqrt{1-\eta^2})$, we have
  \[ c_{n, d} = \frac2\pi \int_{-1}^1 \frac{T_n(\lambda)}{(1-\eta \lambda)^d} \frac{\df \lambda}{\sqrt{1-\lambda^2}} = 2 \Res_{z = \varrho} \frac{z^{n-1}}{(1 - \frac{\eta}2 (z + z^{-1}))^d}, \]
  thus writing~$z = \varrho (1 + \eps)$ and~$\kappa = \varrho^2/(1-\varrho^2)$,
  \[ c_{n, d} =2 \big(\tfrac{1+\varrho^2}{1-\varrho^2}\big)^d \varrho^n [\eps^{d-1}] (1 + \eps)^{n+d-1} (1 - \kappa \eps)^{-d}. \]
  In particular~$c_{n, d} \geq 0$ and
  \begin{equation}
    \label{eq:rel-tailc-C}
    \sum_{n>N} \abs{c_{n, d}} = \frac2{1-\varrho} \Big(\frac{1+\varrho^2}{1-\varrho^2}\Big)^d \varrho^{N+1} C, \qquad C := \sum_{j + k + \ell = d-1} \binom{N+d}{j} \binom{d+\ell-1}{\ell} \Big(\frac{\varrho}{1-\varrho}\Big)^k \kappa^\ell.
  \end{equation}
  We simplify the~$N$-dependence in the sum by extracting a binomial coefficient~$\binom{N+d}{d-1}$. This is the largest among~$\binom{N+d}{j}$ when~$N$ is large; in general we always have~$\binom{N+d}{j} \leq \binom{N+d}{d-1} \binom{d-1}{j}$, which gives
  \begin{align*}
    C &{} \leq \binom{N+d}{d-1} \sum_{k + \ell \leq d-1} \binom{d-1}{k+\ell} \binom{d+\ell-1}{\ell} \Big(\frac{\varrho}{1-\varrho}\Big)^k \kappa^\ell \\
    &{} = \binom{N+d}{d-1} \sum_{\ell \leq m \leq d-1} \binom{d-1}{m} \binom{d+\ell-1}{\ell} \Big(\frac{\varrho}{1-\varrho}\Big)^m \Big(\frac{\varrho}{1+\varrho}\Big)^\ell & (m = k+\ell) \\
    &{} \leq \binom{N+d}{d-1} \Big(1 + \frac{\varrho}{1-\varrho}\Big)^{d-1} \Big(1 - \frac{\varrho}{1 + \varrho}\Big)^{-d}.
  \end{align*}
  Upon inserting in~\eqref{eq:rel-tailc-C} and simplifying, this yields
  \[ \sum_{n>N} c_{n, d} \leq \frac2{(1 - \eta)^d} \varrho^{N+1} \binom{N+d}{d-1}, \]
  and the bound~\eqref{eq:simplebound-E} follows using~$\int_\Delta \df x = 1/(d-1)!$.
\end{proof}

\begin{remark}
  It was proved by Sapogov~\cite{Sapogov1956} that the rate of decay~$\varrho$ is asymptotically optimal as~$N\to\infty$. This can be viewed as a special case of the Bernstein-Walsh-Siciak inequality~\cite{Siciak1962}.
\end{remark}

\section{Integrals on the hyperplane~$\sum_i t_i = 1$}

A notable source of examples where integrals of the shape~$I(P)$ appear is in Harman's sieve theory~\cite{Harman2007}, where the main terms involve constants of the shape
\begin{equation}
  \label{eq:integral-harman}
  I^*(P) := \int_P B\Big(\frac{t_d}{t_{d-1}}\Big) \frac{\df t}{t_1 \dotsb t_d},
\end{equation}
where now~$P\subset \{t\in\R_{>0}^d, \sum_i t_i = 1\}$ is a $(d-1)$-dimensional polytope in~$\R^d$, measured by~$\df t = \df t_1 \dotsb \df t_{d-1}$. (We depart slightly from the notation in~\cite{DrappeauMounier2026}). Here~$B(u) = u \omega(u)$, where~$\omega$ is the Buchstab function~\cite{Bukhshtab1937}.

In this situation, a formula analogous to~\eqref{eq:rel-IP-intFP} can still be used, however the dimension of the associated simplex is still~$d-1$, as the dimension of~$P$, so we lose the advantage of the dimension reduction that was at play in~\eqref{eq:rel-IP-intFP}. It would be beneficial if we could reduce~$I^*(P)$ first to an integral in ambient dimension~$d-1$, so that the simplex dimension (and thus the exponent in the number of points~$\abs{J}$ of the cubature rule) decreases by one.

One naive suggestion, made in~\cite[Section~2.4.1]{DrappeauMounier2026}, was to use the partial fraction decomposition
\begin{equation}
  \label{eq:parfrac}
  \frac1{t_1 \dotsb t_d} = \sum_j \frac1{\prod_{i\neq j} t_i}.
\end{equation}
This reduces the single integral~$I^*(P)$, in ambient dimension~$d$, to~$d$ computations of integrals in ambient dimensions~$d-1$.
Unfortunately the loss factor~$d$ (due to the number of terms in the sum~\eqref{eq:parfrac}) overall outweighed the win from the dimension reduction, so this was not pursued further.

Nevertheless, this suggestion was given to an LLM for investigation, and the following fact came up (see below, after the proof, for historical context).

\begin{theorem}\label{th:hyperplane}
  Let~$P \subset \{t\in \R_{>0}^d, \sum_i t_i = 1\}$. Then the image~$P'$ of~$P$ under the change of variables
  \begin{equation}
    \label{eq:buchstab-change}
    u_i = \frac{t_i}{t_d}, \qquad (1\leq i < d)
  \end{equation}
  is a compact convex polytope in~$\R_{>0}^{d-1}$, and for any measurable map~$F$ on~$\R_{>0}^d$, homogeneous of weight~$0$, we have
  \begin{equation}
    \label{eq:hyperplane-invar}
    \int_P F(t) \frac{\df t_1\dotsb \df t_{d-1}}{t_1 \dotsb t_d} = \int_{P'} F(u_1, \dotsc, u_{d-1}, 1) \frac{\df u_1 \dotsb \df u_{d-1}}{u_1 \dotsb u_{d-1}}.
  \end{equation}
  whenever the integral on the left-hand side is absolutely convergent.
\end{theorem}

In particular, by a permutation of coordinate, we deduce
\[ \int_P B\Big(\frac{t_d}{t_{d-1}}\Big) \frac{\df t_1 \dotsb \df t_{d-1}}{t_1 \dotsb t_d} = \int_{P'} B(u_{d-1}) \frac{\df u}{u_1 \dotsb u_{d-1}} \]
for some polytope~$P'$. This formula is considerably beneficial, from the computational point of view: the dimension of the ambient space dropped by one, and there is no fraction anymore in the argument of the Buchstab function.

\begin{proof}
  Let~$H = \{t\in \R_{>0}^d, \sum_i t_i = 1\}$, and let~$\phi:\R_{>0}^{d-1} \to H$ be defined by
  \[ \phi: (u_1, \dotsc, u_{d-1}) \mapsto \frac1{1 + \sum_{i\leq d-1} u_i} (u_1, \dotsc, u_{d-1}, 1). \]
  This map is not linear, however it is easy to see that the pre-image of a linear half-space~$b + a \cdot t \geq 0$ ($b\in\R, a \in \R^d$) is the half-space
  \[ b' + a' \cdot u \geq 0, \qquad \begin{cases} b' = b + a_d, \\ a' = (a_1 + b, \dotsc, a_{d-1} + b), \end{cases} \]
  thus~$P' := \phi^{-1}(P)$ is a polytope described by the same number of inequalities as~$P$. Moreover, letting~$\tilde \phi = \pi \circ \phi$ with~$\pi$ the projection onto the first~$d-1$ coordinates, the Jacobian of~$\tilde \phi$ is
  \[ J(u) = \frac1{1 + \sum_{i\leq d-1}u_i }I_{d-1} - \frac1{(1 + \sum_{i\leq d-1} u_i)^2} \begin{pmatrix} u_1 \\ \vdots \\ u_{d-1}\end{pmatrix} \cdot \begin{pmatrix} 1 & \dotsc & 1 \end{pmatrix} \]
  with~$I_{d-1}$ the identity matrix. Thus~$\det J(u) = (1 + \sum_{i\leq d-1} u_i)^{-d}$, and
  \begin{equation}
    \label{eq:change-diff}
    \frac{\df t_1 \dotsb \df t_{d-1}}{t_1 \dotsb t_d} = \frac{\df u_1 \dotsb \df u_{d-1}}{u_1 \dotsb u_{d-1}}.
  \end{equation}
  This, along with~$t_{d-1}/t_d = u_{d-1}$, proves the claim.
\end{proof}

While the change of variables~\eqref{eq:buchstab-change} is arguably very natural, it was not obvious from the start that $P'$ would turn out to be a polytope, nor was the differential identity~\eqref{eq:change-diff}.
Unfortunately we have not been able to reconstruct whether the LLM saw a particular \emph{a priori} reason to believe it was worthwhile.
However the LLM did find occurrences of the same idea in the literature:
\begin{itemize}
  \item The oldest one we could ascertain is in~\cite[p.~299-305]{GelfandShilov2016}, where the authors study homogeneous generalized functions and are led to consider various procedures of regularization of integrals.
  In their notation, the integrals in~\eqref{eq:hyperplane-invar} correspond to two different choices of sections~$\Gamma$ (namely~$\sum_i t_i = 1$ or~$t_d = 1$), and the ``independence of~$\Gamma$'' is mentioned on p.~299 there.
  \item It also turns out that this phenomenon is well-known in the physics literature on Feynman integrals, as the Cheng-Wu theorem~\cite[Section~C.10]{ChengWu1987} (see \emph{e.g.} \cite[p.~6]{AbreuEtAl2022} or~\cite[Section~2.5.3.1]{Weinzierl2022}).
\end{itemize}

\section{Implementation and performance}

The algorithm described here was implemented in Sage~\cite{SageMath} (Python / Cython). The code was written by an LLM and reviewed by the author of this note.
It is available under the GNU General Public Licence (v3) at~\url{https://github.com/sarydrappeau/sieve_integral_brion} (see~\cite{github-sieve-integral-brion}).
The documents on this repository describe at more length the various aspects of its implementation, notably what replaces the upper-bound~\eqref{eq:simplebound-E} in the presence of an integrand (as in~\eqref{eq:integral-harman}); and how the singularities at~$g^\perp$ of the terms in~\eqref{eq:brion-log} (which is used to evaluate~$F_P$ at the nodes~$x_i$ of the rule) are avoided.

The performance increase is detailed in the \texttt{README.md} file in~\cite{github-sieve-integral-brion}. We restrict to mentioning the following timing comparison with~\cite{DrappeauMounier2026} under the same conditions (4 cores AMD EPYC 7452 2.2GHz, same requested precision):

\begin{center}
  \begin{tabular}{|l|l|l|}
    \hline
    Integrals & \cite{DrappeauMounier2026} & Present algorithm \\
    \hline
    $I_1, \dotsc, I_9$ from~\cite{Maynard2019} & 37.8s & 3.5s \\
    6-dim. integrals from~\cite[p.~67]{Stadlmann2022} & 94.6s & 2.3s \\
    \hline
  \end{tabular}
\end{center}

We mention that a large proportion of the improvement comes from the fact that all computations are done in ball arithmetic (FLINT's Arb~\cite{flint,Johansson2017}), whereas the LattE software~\cite{DeLoeraEtAl2013} used in~\cite{DrappeauMounier2026,github-sieve-integral} works in exact rational arithmetic.
The algorithm from~\cite{DrappeauMounier2026}, which has been implemented in Sage in~\cite{github-sieve-integral}, is undergoing improvements, notably a version of LattE's vertex-cones integration in real balls, which should mitigate the difference shown in the above table; it is unclear yet to what extent.

\bibliographystyle{abbrv}
\bibliography{brion-radial}

\end{document}